\documentclass[11pt,letterpaper]{amsart}
\usepackage[hmargin=1.18in,vmargin=1.06in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,amsthm,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,hypertexnames=false]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Zhat}{\widehat{\Z}}
\newcommand{\Prob}{\mathbb P}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\im}{im}
\newcommand{\Npos}{\mathbb N_{>0}}
\title{Arithmetic Reconstruction from Trace Laws}
\author{}
\date{}
\begin{document}
\begin{abstract}
Consider compatible finite rings of fixed free rank over $\Z/n!\Z$
with additively generating probability laws. A length is tight
if the least absolute representatives of the regular traces of
products of that many independent draws are uniformly tight.
Suppose the trace pairing is nonsingular over some $\Q_p$.
One tight length $k\geq3$ forces the limiting law to be atomic.
Its atoms span an invertible bimodule over an arithmetic order,
and the tight lengths are the multiples of a period dividing $k$.
The joint array of ordered $k$-fold traces recovers the order.
We give a finite test for an integral tensor to arise in this
way and compute all compatible periods. They form an interval
$m\mid h\mid k$ in the divisibility order. Every such interval
occurs in rank two.

Among such systems of rank at least two with full support
at every finite level, recording which traces are equal at
each level determines the joint trace law up to a global
sign. When both signs occur, the least compatible periods
have the same odd part. Their ratio can attain the largest
power of two dividing $k$. For a maximal order over a local field,
the equality pattern of a single ordered $k$-fold reduced trace
table modulo the square of a uniformizer determines the Brauer
invariant. This depth is sharp for division index greater than two.
\end{abstract}
\maketitle

{\small\noindent AI use: This paper was written by GPT-6.3 Astra through interactive prompting by Roelof van Dijk. All mathematical novelty should be attributed to the LLM.\par}

\section{Introduction}

Let $u\in\Zhat^\times$ be $-1$ at the prime $3$ and $1$
everywhere else. The point mass at $u$ generates every finite
cyclic quotient additively. Its products of even length are
identically $1$. For odd lengths the least absolute representatives
of the products modulo $n!$ tend to infinity, since no integer
has the prescribed components. Thus in rank one a single law
can give integral traces at exactly the even lengths.

In higher rank, can the trace of an ordered product detect
whether the samples come from one integral order? Every law
on an order gives integer traces at every length. The converse
begins with a choice of $d$ products $h_1,\ldots,h_d$ in rank
$d$. Tightness makes the coordinates
\[
                 x\longmapsto (T(xh_1),\ldots,T(xh_d))
\]
integral almost surely, where $T$ is the regular trace in the
inverse limit. A determinant which is nonzero at one prime is
then a nonzero integer, so these same coordinates separate
points at every prime. Applying this argument to both the
samples and their pairwise products produces the two lattices
from which we recover multiplication.

For $n\geq2$ let $A_n$ be an associative unital ring, free of
rank $d>0$ over $\Z/n!\Z$, with a probability law $\mu_n$.
The support of $\mu_n$ generates the additive group. The
quotient of $(A_{n+1},\mu_{n+1})$ at modulus $n!$ is isomorphic
as a measured ring to $(A_n,\mu_n)$. The data consist of
the measured isomorphism class at each level. Write $T_n$ for
the trace of left multiplication on the underlying module.
For independent draws with common law $\mu_n$ and $j\geq1$ put
\[
 \tau_j=\lim_{B\to\infty}\sup_n
    \Prob\{|T_n(X_1\cdots X_j)|_{n!}>B\},
\]
where $|\cdot|_{n!}$ denotes the least absolute value
of an integer representative. We call $j$ tight if $\tau_j=0$.

We say the system has \emph{full trace rank} if the determinant
of $(x,y)\mapsto T_n(xy)$ is nonzero at some level.
An \emph{order} in a finite-dimensional rational algebra is
a unital subring that is a full $\Z$-lattice. We say that
the system \emph{descends} if some order in a semisimple
rational algebra carries an additively generating probability
law with the prescribed measured quotients at every level.
All completions of lattices below are profinite. In the case
of a subgroup of the inverse limit we use the map on
completions induced by inclusion.

\begin{theorem}[Period theorem]\label{thm:period}
Suppose the system has full trace rank and some length
$k\geq3$ is tight. Let $A$ be a
compatible measured inverse limit, with law $\mu$, and let $L$
be the integral span of its positive-mass points. For $i\geq1$
write $L^i$ for the additive span of the ordered products of
$i$ elements of $L$. The following hold.
\begin{enumerate}
\item The law is purely atomic. Each $L^i$ is free of rank
$d$ with completion $A$. There is a semisimple rational
algebra $B=\Q L^k$ of dimension $d$ with order $S=L^k$.
For every prime $p$, the inclusion $S\subset A$ identifies
$B\otimes_\Q\Q_p$ with $A\otimes_{\Zhat}\Q_p$, where scalars
act on $\Q_p$ by projection to $\Z_p$.
\item The least tight length $h$ divides $k$. For every $j\geq1$,
\[
  \tau_j=0\quad\Longleftrightarrow\quad h\mid j
            \quad\Longleftrightarrow\quad L^j=S ,
\]
and $L^i=L^j$ if and only if $i\equiv j\pmod h$.
Multiplication induces isomorphisms
$L^i\otimes_S L^j\simeq L^{i+j}$. In particular each
$L^i$ is an invertible $S$-bimodule.
\item In the product of the rational local algebras there
is a central unit $z$ with
$L^i=A\cap z^i B$. The class of $z$ modulo $Z(B)^\times$
is intrinsic and has order $h$.
\end{enumerate}
Consequently the measured rings descend to a generating
law on one arithmetic order exactly when $h=1$. The order
and law are then unique up to measured isomorphism.
\end{theorem}

Thus two coprime tight lengths, one at least three, suffice
for descent. Proposition~\ref{prop:robust} shows how to
recover one lattice of large mass when the tails are small
relative to the mass outside residue hyperplanes.

There are two observation problems. For descent we know the
measured rings and test one scalar distribution at each length.
For reconstruction we discard the multiplication tables and
observe the joint array
\[
     \bigl(T(X_{i_1}\cdots X_{i_k})\bigr)_{i_1,\ldots,i_k\geq1}
\]
on one sequence of independent samples from the limit. The
indices may repeat. Theorem~\ref{thm:array} recovers $S$ and
identifies the ambiguity in the law. Theorem~\ref{thm:interval}
determines which periods this ambiguity permits.
Theorem~\ref{thm:recognition} decides whether an integral
tensor admits a realization and computes its least possible
period. For a maximal centre the answer is
given by the Grunwald--Wang obstruction
(Corollary~\ref{cor:wang}). In particular, one array can
force every realization to fail descent.

\subsection{Higher trace forms}
For the diagonal polynomial $x\mapsto\Tr_{\rm red}(x^k)$
on a central simple algebra in characteristic zero, O'Ryan
and Shapiro \cite[Theorem~3.1]{OS} classified similarities
for $k\geq3$. Their classification allows automorphisms and
antiautomorphisms along with scalars. The ordered form
distinguishes the two directions of multiplication.
Reichstein \cite{Reichstein} proved that a central simple
algebra and its ordered higher reduced trace form have the
same essential dimension when the characteristic does not
divide the degree of the algebra.
Florence \cite[Proposition~1.1 and
Theorem~1.2]{Florence} treated separable algebras and identified
the symmetries of the ordered form as algebra automorphisms
together with central roots of unity. In characteristic zero
the regular trace on each simple factor is the reduced trace
to the base field multiplied by the degree over its centre.

Tightness produces a common integral lattice at all primes.
Transferring an endomorphism between adjacent arguments,
as in the adjoint construction for bilinear maps \cite{Wilson},
recovers the
order acting on that lattice. Its integral centre determines
which central roots preserve the completed order. Varying
the centre in $\Q^2$ realizes every interval of periods.

When the pairing is singular, the regular trace factors
through the semisimple quotient with weights given by the
multiplicities of the simple modules. A length $k\geq3$
can then be the sole tight length. A second tight length
forces periodicity on the quotient (Theorem~\ref{thm:singular}).

\subsection{Local invariants and global types}
For central simple algebras of degree $b$ over $\Q$ the
maximum number of distinct patterns of Brauer invariants at
$m$ prescribed primes compatible with one integral pair
form is $(b/\gcd(b,2))^m$ (Theorem~\ref{thm:odd}).
For a marked local factor, the minimum image entropy of the
ordered triple form determines the division index for every
full unital order (Theorem~\ref{thm:index}). Opposite
algebras have the same entropy for each slice.

Section~\ref{sec:anonymous} uses the positions of equal entries
in a single finite table. Two rows with full joint image let us
identify their sum and recover addition on an ideal of
values. Leaving two slots free then recovers
multiplication on a quotient (Theorem~\ref{thm:anonymous}).
With full support at every finite level in rank at least two,
the equality patterns recover the joint array law at a tight
length $k\geq3$ up to a common sign (Theorem~\ref{thm:sign}).
For $k$ a power of two, this sign can decide whether period
one occurs or period $k$ is forced (Corollary~\ref{cor:unsigned}).
For a maximal order, the two actions of the residue centre on
the first radical layer give the numerator of the local Brauer
invariant (Theorem~\ref{thm:orientation}). For arbitrary
$\Z_p$-orders, Corollary~\ref{cor:nonmax-orientation} bounds
the required precision in terms of the scalar trace pairing.

The resulting local invariants determine the global central
simple algebra once its centre, degree and archimedean forms
are given. All maximal orders in this algebra have the same
separate local trace tables. Theorem~\ref{thm:reduced-type}
reads the reduced norm class from products with a fixed
reference order. Under the Eichler condition this class
determines the global type.
The example in Section~\ref{sec:types} separates two types
in $M_3(\Q(\sqrt{-23}))$ exchanged by transposition.

\section{The integral frame}

Choose quotient isomorphisms and pass to the inverse limit $A$.
The consistent cylinder probabilities give its law $\mu$.
For each prime $p$ set $A_p=A\otimes_{\Zhat}\Z_p$.
Additively
\[
  A=\prod_p A_p\simeq \Zhat^{\,d},\qquad
  D_p=A_p\otimes_{\Z_p}\Q_p,\qquad
  \mathcal D=\prod_p D_p .
\]
Indeed a basis modulo $p$ lifts to a basis at
every higher $p$-power by the unit determinant test. The
Chinese remainder theorem combines the lifts and gives
$A/n!A\simeq A_n$. The factors are rings by the central
scalar idempotents.
All choices of quotient isomorphisms give isomorphic
measured limits. A measured isomorphism of their top finite
levels descends through the canonical quotients. The tree
of compatible isomorphisms is finitely branching and has nodes
at every level, so has an infinite path. The same argument
compares any two measured systems with the same finite
isomorphism classes.

Let $T$ denote componentwise regular trace on $\mathcal D$.
We embed $\Q$ diagonally in $\prod_p\Q_p$ and $\Z$ in $\Zhat$.
Full trace rank
is equivalent to nonsingularity of the pairing on some $D_{p_0}$,
since a nonzero $p$-adic determinant survives at some depth.
We assume full trace rank until Section~\ref{sec:singular}.
For $a\in\Zhat$ the absolute values of least representatives
in the nested factorial moduli are nondecreasing. They
are bounded exactly when $a$ is a diagonal integer. Indeed,
the sets of possible integer lifts in a fixed bounded interval
are finite and nested.
For fixed $B$ the events in the definition of $\tau_j$ thus
increase with $n$. Their union is the event that the limiting
trace lies outside $\Z\cap[-B,B]$. Letting $B$ increase gives
\begin{equation}\label{eq:tail}
   \tau_j=\Prob\{T(X_1\cdots X_j)\notin\Z\}.
\end{equation}

\begin{lemma}[Integral frame]\label{lem:frame}
Suppose $h_1,\ldots,h_d\in A$ form a basis of $D_{p_0}$ over
$\Q_{p_0}$ after projection and the subgroup $P\subset A$
spans modulo every prime. If $T(xh_i)\in\Z$ for all
$x\in P$ and all $i$, then $P$ is
free of rank $d$, all local trace pairings are nonsingular,
and
\[
 P=\{x\in A:T(xh_i)\in\Z\ \text{for all }i\}
     =A\cap\Q P,\qquad \widehat P=A .
\]
\end{lemma}
\begin{proof}
Choose $g_1,\ldots,g_d\in P$ forming a basis modulo $p_0$.
The determinant of $(T(g_jh_i))_{j,i}$ is an ordinary nonzero
integer, since the pairing at $p_0$ is nonsingular.
It is therefore nonzero over every $\Q_p$, forcing each
local trace pairing to be nonsingular and the map
$x\mapsto(T(xh_i))_i$ to be injective. It identifies the
preimage of $\Z^d$ with a rank-$d$ subgroup of $\Z^d$.
Both the preimage and $P$ generate modulo every prime.
A basis of either group maps to a basis modulo every
prime, hence to a basis over every $\Z_p$. Both groups
therefore have completion $A$. The inclusion
between them thus has determinant a unit at every prime and
is an equality. In a basis of $P$
the equality $P=A\cap\Q P$ is
$\Zhat\cap\Q=\Z$.
\end{proof}

Fix a tight length $k\geq3$. At each prime the support of
any positive-length product law spans $A/pA$. Indeed the
support of one draw spans, so multilinearity gives all
products of arbitrary arguments, including $x\cdot1\cdots1$.
By \eqref{eq:tail} and Fubini, almost every $(k-1)$-fold
product $h$ satisfies $T(Xh)\in\Z$ almost surely in $X$.
We can choose $d$ such products $h_i$ forming a basis modulo
$p_0$, since each point of the reduced support has positive
probability. The subgroup
\[
                 P=\{x\in A:T(xh_i)\in\Z\text{ for all }i\}
\]
has full measure and hence spans modulo every prime.
Lemma~\ref{lem:frame} makes $P$ countable. Thus the atoms
carry the whole law. Their span $L$ again spans modulo
every prime, so the lemma with the same $h_i$ gives $L=P$.

Every tuple of atoms has positive product probability, so
tightness and multilinearity give $T(L^k)\subset\Z$.
For $1\leq i<k$, take a frame from $L^{k-i}$ and apply
Lemma~\ref{lem:frame} to $P=L^i$. Since $k\geq3$, this
gives two lattices $L$ and $L^2$ of rank $d$ with completion $A$.

\section{The cyclic bimodule}\label{sec:cyclic}

Set $W_i=\Q L^i\subset\mathcal D$. Every rational basis of $W_1$ or $W_2$
is locally a basis at every prime. The determinant of the
left multiplication map $W_1\to W_2$ by a variable
$u\in W_1$ is a rational polynomial in the coordinates
of $u$. After base change to $\Q_{p_0}$ it is nonzero,
as can be seen by evaluating at the identity. It takes
a nonzero value at some rational choice $u$. The same
$u$ is invertible in every $D_p$ because its left
multiplication is bijective there. Right multiplication is
then also bijective, locally and rationally. Thus
\[
        u W_1=W_2=W_1u .
\]
The space $B=u^{-1}W_1=W_1u^{-1}$ contains $1$ and is
normalized by $u$. Its products span
$u^{-1}W_2u^{-1}=B$, so $B$ is a unital algebra. Its base
change to $\Q_p$ is $D_p$.
The rational regular trace form of $B$ is nonsingular,
since every local one is. The Jacobson radical pairs
to zero with the entire algebra (it is nilpotent, and
left multiplication by a nilpotent has zero trace).
Thus $B$ is semisimple.

To exhibit the central unit, let $\sigma(b)=ubu^{-1}$ on $B$.
The rational linear space
\[
  \{v\in B:vb=\sigma(b)v\text{ for every }b\in B\}
\]
has an invertible local member at $p_0$, namely $u_{p_0}$.
Base change of the linear system and the same polynomial
argument give a rational invertible member $v\in B$.
Then $z=v^{-1}u$ commutes with $B$. As $B$ spans $D_p$
at each prime, $z$ is central in $\mathcal D$. Since
$W_1=uB=zB$, taking products gives $W_i=z^iB$ for every $i\geq1$.

For every $i$, the group $L^i$ is finitely generated by
words in a basis of $L$ and its rational span has
dimension $d$. It spans modulo every prime, so an
integral basis is a basis at every local factor. Hence
\begin{equation}\label{eq:power}
                 L^i=A\cap z^iB,\qquad\widehat{L^i}=A.
\end{equation}
By atomicity and multilinearity, tightness at $j$ is
equivalent to $T(z^jB)\subset\Q$, using integrality
at every prime to pass between rational and integral traces
on the lattice. This holds if and only if $z^j\in B$.
Indeed the rational functional $b\mapsto T(z^jb)$
is represented by a vector of $B$ under its nonsingular
trace pairing. At every prime that vector must equal
$z_p^j$. Conversely, if $z^j\in B$, the traces on $z^jB$
are rational by base change from $B$.
As $z$ is central and locally invertible, a rational power
is a unit of the centre of $B$.

The order of the class of $z$ modulo $Z(B)^\times$
is therefore a positive divisor $h$ of $k$.
Equation~\eqref{eq:power} gives $L^k=A\cap B=S$,
a unital order. The equality criterion for all powers
follows from $z^iB=z^jB$ exactly when $z^{i-j}\in
Z(B)^\times$. The class of $z$ is intrinsic since
$B=\Q L^k$ is intrinsic, and two central units yielding
the same $W_1$ differ by a central rational unit.

In particular $SL^i=L^iS=L^{k+i}=L^i$, with products of
lattices denoting their additive spans. To invert the map
$L^i\otimes_S L^j\to L^{i+j}$, choose $\ell>0$ with
$i+\ell\equiv0\pmod h$.
There are $a_t\in L^i$, $b_t\in L^\ell$ such that
$1=\sum_t a_t b_t$ by the definition of $L^{i+\ell}=S$.
The inverse to multiplication on $L^i\otimes_S L^j$
sends $w$ to $\sum_t a_t\otimes b_tw$.
Indeed $b_tw\in L^j$ and $\sum_t a_t b_tw=w$. For
$x\in L^i$ and $y\in L^j$, the inclusion $b_tx\in S$ gives
\[
 \sum_t a_t\otimes b_txy=\sum_t a_tb_tx\otimes y=x\otimes y.
\]
At period one $L=S$ and its completion is $A$, so reduction
of the atom law on $S$ gives every prescribed finite law.
Conversely any descending law gives integer traces at all
lengths. A measured isomorphism of the completions carries
atoms to atoms, hence restricts to a measured isomorphism
of the orders they generate.

\subsection{The size of a trace defect}
Define the generation parameter
\[
 \beta=\inf_{p,\,H}\Prob\{X\bmod p\notin H\},
\]
with $H$ a linear hyperplane of $A/pA$.
Under Theorem~\ref{thm:period} it is positive, since a
finite set of atoms generates $L$. Every proper subgroup
of $L$ misses at least $\beta$ mass. Indeed the quotient
by such a subgroup has a prime-order quotient, and the
resulting hyperplane of $L/pL$ corresponds to one of $A/pA$.
More generally a nonzero multiadditive map from $L^{\times j}$ into an
abelian group is nonzero on independent draws with
probability at least $\beta^j$. The inputs in its first
slot that kill all remaining values form a proper subgroup.
Induction applies outside that subgroup.
Applying this to the product trace modulo diagonal integers
gives $\tau_j\geq\beta^j$ if $h\nmid j$. Equality can hold
at all the failing lengths simultaneously. In $\Zhat^2$
with coordinatewise multiplication put masses $b,1-b$ on
$(u,0),(0,1)$, where $0<b\leq1/2$ and $u$ is the sign
from the introduction. Then $\beta=b$, and at odd length $j$
precisely the constant word in the first atom fails.

\begin{proposition}[Exceptional mass]\label{prop:robust}
Assume full trace rank. For the original law suppose
$0<2\delta<\beta$ and
\[
 \tau_k<\min\{\delta\beta^{k-1}/d,(\beta-\delta)^k\},
       \qquad k\geq3.
\]
There is a unique free full lattice $L\subset A$ with
completion $A$ carrying at least $1-\delta$ mass. The
conditioned law satisfies Theorem~\ref{thm:period}, and every
further length $j$ with original $\tau_j<(\beta-\delta)^j$
is a multiple of the resulting period. In particular approximate
tests at coprime lengths with these bounds give one measured
order after a common deletion changing all finite laws by at
most $\delta$ in total variation. Writing $\epsilon=1-\mu(L)$,
we also have
\[
     k\epsilon(\beta-\epsilon)^{k-1}\leq\tau_k .
\]
\end{proposition}
\begin{proof}
The length-$(k-1)$ product law misses every hyperplane
modulo every prime with probability at least
$\beta^{k-1}$, by the same multiadditive argument and
insertion of identities. Markov's inequality and the
first bound on $\tau_k$ show that the words $h$ with
$\Prob_X\{T(Xh)\notin\Z\}\leq\delta/d$ span modulo
$p_0$. Select a frame among them. By the union bound its
integral preimage $L$ carries mass at least $1-\delta$,
so it spans modulo every prime. Lemma~\ref{lem:frame}
gives $\widehat L=A$. Each proper subgroup of $L$ lies in
a residue hyperplane and hence misses at least $\beta-\delta$
mass inside $L$. Thus the retained atoms generate $L$.
If the trace modulo $\Z$ were nonzero on $L^{\times j}$,
the multiadditive argument applied to the unnormalized
restriction of $\mu$ would give $\tau_j\geq(\beta-\delta)^j$.
This proves tightness for the conditioned law at every
indicated length, including $k$. The intersection of two candidate
lattices carries mass at least $1-2\delta>1-\beta$, so
it spans modulo every prime and equals both lattices.
Conditioning changes the law by $\epsilon$ in total variation,
and projection to any finite quotient contracts this distance.

For $x\notin L$ the map
$(y_2,\ldots,y_k)\mapsto T(xy_2\cdots y_k)\bmod\Z$ on
$L^{\times(k-1)}$ is nonzero by Lemma~\ref{lem:frame}
with a frame from $L^{k-1}$. The restriction to $L$ now
gives a lower bound $(\beta-\epsilon)^{k-1}$ for its
nonzero mass. By cyclicity the same estimate holds in
each position. The $k$ events with exactly one draw outside
$L$ are disjoint, giving the inequality.
\end{proof}

\section{Reading the order from one tensor}

Let $F(x_1,\ldots,x_k)=T(x_1\cdots x_k)$ be the
integral tensor on $L$ at a tight length $k\geq3$.
Write $\mathbf w=(w_3,\ldots,w_k)$. The following
subring of $\End_{\Z}(L)$ is canonically the recovered order.
\begin{equation}\label{eq:adjoint}
 \left\{U:\exists V\in\End_{\Z}(L),\quad
 F(x,Uy,\mathbf w)=F(Vx,y,\mathbf w)
 \text{ for all }x,y,\mathbf w\right\}.
\end{equation}
In fact $b\in S$ gives $U(y)=by$, $V(x)=xb$.
Conversely extend the equations locally. The products in
the last $k-2$ slots span the algebra, so nonsingularity
of regular trace gives $xU(y)=V(x)y$. Substitute the
identity in each of the first two positions to see that
$U,V$ are the left and right actions of one $b\in A$.
As $bL\subset L$, we have $bzB\subset zB$. Centrality
of $z$ implies $b\in B$, hence $b\in S$.
The mate $V$ is unique and the ring operation in
\eqref{eq:adjoint} is composition. Solving this integral
linear system on the additive lattice recovers the order
with the identity endomorphism as its unit.

The infinite joint ordered trace array of length $k$ on iid
draws recovers the lattice, tensor and measure. Almost surely the
sample contains every atom. On the free abelian group on
the sample indices, extend the array multilinearly and
divide out its first-slot kernel. The map sending the
generators to the actual atoms is onto $L$. Its kernel
is exactly this first-slot kernel by nonsingularity of
the local pairing and spanning by products. Frequencies
of the quotient generators recover the atom masses
simultaneously by the strong law on the countable atom set.

\begin{theorem}[Exact ambiguity]\label{thm:array}
Two systems satisfying Theorem~\ref{thm:period} with a common
tight length $k\geq3$ have equal laws of their infinite joint
ordered $k$-trace arrays if and only if there are an
isomorphism $\theta:S\simeq S'$ of the recovered orders
and a central unit $\xi\in Z(A')^\times$, $\xi^k=1$,
such that
\[
                 \mu'=(\xi\widehat\theta)_*\mu .
\]
If we also observe arrays at other positive lengths on
the same samples, with entries in $\Zhat$, the root
condition becomes $\xi^g=1$ with $g$ the gcd of all
observed lengths.
\end{theorem}
\begin{proof}
Couple the two infinite samples over their common array,
by conditioning on the array and taking the product of
the conditional laws. These are standard Borel spaces
and regular conditional laws exist. The common first-slot
kernel construction gives an integral isomorphism
$P:L\simeq L'$ preserving both the tensor and the law.
Conjugation by $P$ in \eqref{eq:adjoint} gives
$\theta:S\simeq S'$. Uniqueness of the mate also shows
that $P$ intertwines right multiplication by the same
$\theta$. On the completions the additive map
$Q=\widehat P\widehat\theta^{-1}:A'\simeq A'$ commutes
with both multiplication actions of the dense order,
so with those of all $A'$. It must be multiplication
by the central unit $\xi=Q(1)$.
Continuity extends the tensor identity to $A'$.
Substituting identities in all but one slot, since
ring isomorphisms preserve regular trace, gives
$T'((\xi^k-1)x)=0$ for every $x\in A'$. Nonsingularity
at each prime implies the root condition. Conversely
this condition preserves the trace arrays of transported
samples. Every atom occurs in the coupled sample, so the
same $P$ preserves each additional array on all tuples of
atoms. Multilinearity and density extend these identities
to the completions at every observed length.
The root test at each length and B\'ezout give the gcd.
\end{proof}

In particular two coprime tight lengths observed jointly
recover the measured order. The scalar histograms alone can
lose the order of the factors. For example, on $M_2(\Z)$
give the four matrix units distinct positive masses summing
to one. Transposing every draw preserves every scalar product
trace distribution by reversal of the iid word. A measured
ring isomorphism would have to transpose each matrix unit,
which is incompatible with $E_{12}E_{21}=E_{11}$.

\begin{corollary}
The joint $k$-trace array of $d$ iid samples, allowing
repeated indices, determines the rational algebra $B$
in law at any tight $k\geq3$.
\end{corollary}
\begin{proof}
The first-slot flattening of the observed array has rank
$d$ exactly when the samples form a rational basis of
$\Q L$. Rational dependence forces a row relation.
On a basis the remaining slots detect every nonzero
vector. This event has positive probability. Apply
\eqref{eq:adjoint} over $\Q$ to any full-rank array
of positive probability. Its adjoint algebra is $B$ by
the same argument. A law supported on an integral basis
with masses $b_1,\ldots,b_d$ gives this event probability
$d!\prod_i b_i$, arbitrarily small for $d>1$.
\end{proof}

\subsection{Finite precision}
At any depth $n$ put $R=A_p/p^nA_p$ and let $K_n$ be the
first-slot kernel of the tensor on $R$. Inserting identities
shows that $K_n=\{x:T(xR)=0\bmod p^n\}$. This is a two-sided
ideal by cyclicity. The tensor descends in every slot to
$R/K_n$, where its associated pair form has zero kernel.
Applying \eqref{eq:adjoint} to the quotient tensor recovers
the ring $R/K_n$ at every depth.

At a prime $p$, let $a$ be the largest Smith valuation of
the regular trace pairing on $A_p$. For $n>a$, one
ordered $k$-tensor on the unnamed additive module
$A_p/p^n A_p$ determines the ring modulo $p^{n-a}$.
Indeed solve \eqref{eq:adjoint} modulo $p^n$ and reduce
the resulting endomorphisms $U$ modulo $p^{n-a}$.
Products in the remaining slots span and the kernel of
the pairing modulo $p^n$ is contained in $p^{n-a}A_p$.
Thus $xU(y)-V(x)y\in p^{n-a}A_p$ for all $x,y$.
Putting $x=1$ shows every reduced operator is a left
multiplication. All left multiplications occur, by taking
right multiplication as mate. The image with composition
is therefore the reduced ring in its faithful regular
representation. Moreover the product map on the other
slots is split surjective by insertion of identities,
so the Smith entries of the first-slot flattening
give the Smith entries of the pair trace form. Thus $a$
is itself read from the tensor once all $d$ entries
are nonzero at the observation depth.

The digit loss is sharp for this adjoint procedure.
If $a>0$ and $d>1$, choose a primitive Smith direction
$v$ with $T(vA_p)\subset p^a\Z_p$ and a surjective
linear functional $\ell$ killing the identity (which is
primitive). Then
$U(y)=p^{n-a}\ell(y)v$, $V=0$ satisfy the modular
equations by cyclicity of trace. Modulo $p^{n-a+1}$ we have
$U(1)=0$ and $U\ne0$, which rules out left multiplication.

\section{The periods of a fixed array}

Fix a joint array law at a tight length $k\geq3$ and one
realization as in Theorem~\ref{thm:period}. Put
\[
 C=Z(\mathcal D)^\times/Z(B)^\times,\qquad
 U=\im\bigl(\{\xi\in Z(A)^\times:\xi^k=1\}\longrightarrow C\bigr).
\]
Using the order isomorphisms supplied by Theorem~\ref{thm:array}
to identify the realizations, the possible central classes
form $[z]U$.
The period of a realization is the order of its class in $C$.

\begin{theorem}[Periods of one array]\label{thm:interval}
There is a divisor $m$ of $k$ such that the possible periods
are exactly
\[
                 \{h:m\mid h,\ h\mid k\}.
\]
Every such set occurs for a commutative system of rank two.
\end{theorem}
\begin{proof}
The coset lies in the $k$-torsion of $C$. Decompose this
abelian group into its primary parts. The projections are
integer powers by the Chinese remainder theorem, so $U$
decomposes with it. In each primary coset choose a member
of least order. The product of these members has order $m$
dividing every possible order.

Let $w$ represent this member and take $m\mid h\mid k$.
If $h=1$ the chosen member already has the desired order.
For $h>1$ there are primes $p$ outside any prescribed
finite set with a unit $\eta\in\Z_p^\times$ of order $h$.
Indeed choose a large positive multiple $N$ of $h$ and of
the excluded primes. A prime divisor of the cyclotomic value
$\Phi_h(N)>1$ divides neither $N$ nor $h$, since $\Phi_h(0)=1$.
Modulo that prime the factors of $X^h-1$ have disjoint roots,
so $N$ has order $h$. Lift this simple root to $\Z_p$.

Fix an auxiliary prime $q$. For each
$1\leq j<h$ there is at most one element of $Z(B)^\times$
agreeing with $w_q^j$ at $q$, by injectivity of base change.
If it exists and $w^j$ differs from it, retain one prime
witnessing the difference. Choose $p$ outside these finitely
many primes and $q$. Multiply $w$ at $p$ alone by the scalar
$\eta$. The $h$th power remains rational. Each previously
nonrational $j$th power still fails at the retained places,
and each previously rational one now fails at $p$ because
$\eta^j\ne1$. This realizes period $h$ by an allowed twist.

For $m=1$ start with the ordinary basis law on $\Z^2$.
For $m>1$ take distinct odd primes $p,q$ with a unit
$\eta\in\Z_p^\times$ of order $m$ whose reduction has order
$m$. In $\Q^2$ take the order
\[
         S=\{(a,b)\in\Z^2:a\equiv b\pmod{pq}\}.
\]
Set $z_p=(\eta,1)$ and $z_v=1$ at every other prime. Take
$A=\widehat S$ and $L=A\cap z\Q^2$. To see the completion
directly, write $L=zI$, where
\[
 I=\{(a,b)\in\Z^2:\eta a\equiv b\pmod p,\ a\equiv b\pmod q\}.
\]
These congruences give $z_v I_v=S_v$ at every prime $v$.
Give a basis of $L$ uniform mass. Since $z^m=1$, the length
$m$ is tight and $L^m=S$ by local equality. The same holds
at length $k$. The class of $z$ has order $m$.

If $(z\xi)^j$ is rational for an allowed twist, its two
coordinates are rational roots of unity, hence signs.
At $q$ the coordinates agree modulo $q$, forcing identical
signs. At $p$ their ratio reduces to $\eta^j$ since the
coordinates of $\xi_p$ agree modulo $p$. Thus $m\mid j$,
as required.
\end{proof}

Starting with any generating law on an order, the scalar
twist in this proof realizes every period $h$ while preserving
all the joint arrays of lengths divisible by $h$. This gives
necessity of the gcd condition for a universal descent test.

\subsection{Computing the minimum period}
The two adjoint actions define the subgroup
\[
       E=\{e\in L:se=es\text{ for every }s\in S\}.
\]
Write $T_S$ for regular trace on $S$.

\begin{proposition}\label{prop:one}
The minimum period is one if and only if there exists $e\in E$
such that $Se=L$ and
\[
                   F(se,e,\ldots,e)=T_S(s)\qquad(s\in S).
\]
\end{proposition}
\begin{proof}
In a descending realization take $e=1$ and transport it
by the measured bimodule isomorphism in Theorem~\ref{thm:array}.
Conversely, completion makes $e$ central with $Ae=A$, hence
a unit. The displayed equality gives $T((e^k-1)S)=0$,
whence $e^k=1$ by density and nonsingularity.
Twisting by $e^{-1}$ sends $L$ to $S$.
\end{proof}

To test an arbitrary divisor of $k$, use the two actions
in \eqref{eq:adjoint} to choose a rational
$B$-bimodule isomorphism
\[
                f:\Q L\longrightarrow B,\qquad J=f(L).
\]
Such a map exists by the central factorization. It can be
found by solving the linear intertwining equations and
choosing a point where the determinant is nonzero. Any
choice identifies $x\in\Q L$ with $z^{-1}x$ for a suitable
representative $z$, since bimodule automorphisms of $B$ are
central multiplications. Consequently
\[
 F(f^{-1}b_1,\ldots,f^{-1}b_k)=T_B(a b_1\cdots b_k),
 \qquad a=z^k\in Z(B)^\times ,
\]
where $T_B$ is regular trace. Setting $b_2=\cdots=b_k=1$
determines $a$ by rational trace duality.

\begin{proposition}[Finite period test]\label{prop:test}
For $h\mid k$, period $h$ occurs if and only if there is a
$t\in Z(B)^\times$ with $t^{k/h}=a$ such that at every
rational prime $p$ there is a $w_p\in Z(B\otimes\Q_p)^\times$
with
\[
                w_p^h=t,\qquad w_p J_p=S_p ,
\]
where subscripts denote extension of lattices to $\Z_p$.
These conditions are decidable from the finite integral tensor
in a basis of $L$.
\end{proposition}
\begin{proof}
In a realization of period $h$ take $w=z\xi$ and $t=w^h$.
Indeed $zJ=L$ gives $z_pJ_p=S_p$ by completion, and
$\xi_p$ preserves $S_p$.
Conversely the local choices give $w^k=a$, and $w/z$
preserves $\widehat S$ because both $w$ and $z$ take
$\widehat J$ onto $\widehat S$. Thus $w/z$ is an allowed
twist. Its application gives period dividing $h$, and
Theorem~\ref{thm:interval} then gives period exactly $h$.

Factor $X^{k/h}-a$ in the field factors of $Z(B)$ to list
the finitely many candidates $t$. For each candidate exclude
temporarily the primes where $J_p\ne S_p$, the centre order
is nonmaximal, $t$ is a nonunit, or $p\mid h$. These finite
sets are read from lattice indices, the conductor and the
principal fractional ideal of $t$. Elsewhere the lattice
condition is automatic for any root. In each field factor
$K$, take the splitting field of $X^h-t_K$, with $t_K$
the corresponding component of $t$. At the remaining places
the polynomial has unit discriminant, and a local root exists
exactly when Frobenius fixes a root, by reduction and simple
lifting. By Chebotarev \cite[Theorem~VIII.7.4]{Milne}, every
conjugacy class occurs outside the excluded set. Thus one
checks whether every group element fixes some root.

At an excluded prime enumerate the local roots in each field
factor and test the lattice equality for their finitely many
combinations. Explicitly, first divide the valuation of $t_K$
by $h$, rejecting a nonintegral result, and remove this power
of a uniformizer from the prospective root. For the resulting
unit equation, solutions modulo the uniformizer to exponent
$2v(h)+1$ lift by Hensel's lemma, with $v$ normalized at the
place. Every root is obtained this way. For each combination
compute the matrix from a basis of $J_p$ to a basis of $S_p$
under multiplication by the root. Integrality of the entries
and invertibility modulo $p$ require only finite precision,
since the change-of-basis denominators are known.
\end{proof}

\subsection{Recognition of integral tensors}
We now start from a free abelian group $L$ of rank $d>0$
with an integral $k$-linear form $F$, $k\geq3$. A realization
identifies $(L,F)$ with the atom lattice and ordered trace
form of a system in Theorem~\ref{thm:period}.

\begin{theorem}[Integral tensor recognition]\label{thm:recognition}
Write $W=\Q\otimes_\Z L$. A realization exists exactly
when the following three tests succeed.
\begin{enumerate}
\item Require cyclic invariance of $F$ and zero first-slot
kernel. Form $S$ by \eqref{eq:adjoint} and $B=\Q\otimes_\Z S$.
Require $\dim_\Q B=d$ and nonsingularity of the regular
trace pairing of $B$.
\item Use the operator and its mate for the left and right
actions on $W$. Require an $e\in W$ with $be=eb$ for all
$b\in B$ such that $g:B\to W$, $g(b)=be$, is invertible.
\item Put $J=g^{-1}(L)$. Determine $a\in B$ by
\[
               T_B(ab)=F(g(b),e,\ldots,e)\qquad(b\in B).
\]
Require at each prime $p$ a central $w_p\in(B\otimes\Q_p)^\times$
with $w_p^k=a$ and $w_pJ_p=S_p$.
\end{enumerate}
The tests are finite. On success, the divisors passing
Proposition~\ref{prop:test} are exactly the possible periods,
and any additively generating law on $L$ realizes each of them.
\end{theorem}
\begin{proof}
In a realization cyclic invariance follows from the trace
identity, the first-slot kernel vanishes by trace duality,
and \eqref{eq:adjoint} recovers the order. The factorization
$\Q L=zB$ gives $e=z$. Every other such generator is $zc$
for a central unit $c$ of $B$. For this choice, $a=(zc)^k$
and $w_p=z_pc$ solve the last test by completion.

Conversely, zero first-slot kernel gives a unique mate to
each operator. Composition reverses the order of the mates.
The two actions commute, since cyclic invariance lets us
transfer operators across either boundary of the middle slot.
For $b,c\in B$ and the remaining arguments suppressed,
\[
 \begin{aligned}
 F(x,b(yc),z,\ldots)
 &=F(xb,yc,z,\ldots)=F(xb,y,cz,\ldots)\\
 &=F(x,by,cz,\ldots)=F(x,(by)c,z,\ldots).
 \end{aligned}
\]
The second-slot kernel vanishes by cyclicity. Hence $W$ is
a $B$-bimodule and the condition $be=eb$ makes $g$ a
bimodule isomorphism. The space of candidate vectors $e$
is cut out by linear equations. On that space the determinant
of $g$ is a polynomial over $\Q$, so a nonzero polynomial
gives a suitable rational point.

Transferring each factor to the preceding slot now gives
\[
          F(g(b_1),\ldots,g(b_k))=T_B(a b_1\cdots b_k).
\]
Cyclicity implies $T_B((ab-ba)c)=0$ for all $b,c\in B$.
Thus $a$ is central. Its multiplication has zero kernel by
the first-slot test, so $a$ is a unit. The regular trace
pairing makes $B$ semisimple by the radical argument of
Section~\ref{sec:cyclic}.

The last test is now the finite arithmetic test of
Proposition~\ref{prop:test} with $h=k$. Suppose it succeeds.
Map $L$ to $\widehat S$ by $x\mapsto (w_pg^{-1}(x))_p$.
This identifies the completion of $L$ with $\widehat S$,
and the displayed identity identifies its tensor with the
regular product trace there. Push the chosen probability
law forward and reduce modulo $n!$. The reductions generate
additively, the trace pairing has full rank, and the length
$k$ is tight because $F$ is integral. This constructs a
realization, so Proposition~\ref{prop:test} applies to every
divisor of $k$.
\end{proof}

The lattice condition at a single prime can decide the test.
For odd $k\geq3$ and an odd prime $p$, put
\[
 S=\{(x,y)\in\Z^2:x\equiv y\pmod p\},\qquad
 a=(-1,1),\qquad F(x_1,\ldots,x_k)=T_{\Q^2}(a x_1\cdots x_k)
\]
on $L=S$. Over $\Q$ the adjoint equations give multiplication
by elements of $\Q^2$, since $a$ is invertible. The integral
operators correspond to the multipliers of $S$, precisely $S$
since $1\in S$. Thus the first two tests pass with $e=1$.
The element $a$ is its own $k$th root. At $p$, any root $w_p$
preserving $S_p$ would belong to $S_p$, forcing $a\in S_p$.
The two components of $a$ are distinct modulo $p$, so this
integral tensor has no realization.

\subsection{Maximal centres and the eighth-power obstruction}
Suppose $Z(S)$ is the maximal order of $Z(B)$. If $z^k=c^k$
for $c\in Z(B)^\times$, then $z/c$ is a root of unity in
each local centre. It and its inverse are integral, so
$z/c\in Z(A)^\times$ by maximality. Twisting by its inverse
gives period one. Conversely, if $z\xi=c$ is rational for
an allowed twist, then $z^k=c^k$.

For each field factor $K$ of $Z(B)$ let $a_K$ be the
component of $z^k$ and let $s_K$ be the largest $s\geq2$
such that $\Q(\zeta_{2^s}+\zeta_{2^s}^{-1})\subset K$,
with $\zeta_n$ a primitive $n$th root of unity.

\begin{corollary}\label{cor:wang}
For a maximal centre the minimum period is
\[
       m=\mathop{\rm lcm}_{K:\, a_K\notin K^{\times k}}
                        2^{s_K+1},
\]
with the empty least common multiple equal to one.
\end{corollary}
\begin{proof}
Fix a field factor with $a_K\notin K^{\times k}$. The
Grunwald--Wang theorem on powers \cite[Appendix~A]{Conrad},
with the archimedean places omitted, applies since $a_K$
is a $k$th power at every finite place. In its exceptional
case $t=2^{s_K+1}$ divides $k$, and for
$u=2+\zeta_{2^{s_K}}+\zeta_{2^{s_K}}^{-1}$ we have
\[
             a_K=c^k u^{k/2}\quad(c\in K^\times).
\]
The exceptional condition on the field and the dyadic places
is the same for $t$ as for $k$. Thus $u^{t/2}$ is a $t$th
power at every finite place. Choose local $t$th roots of
$c^t u^{t/2}$. Their $k$th powers are $a_K$, so they differ
from the original components of $z$ by integral $k$th roots
of unity. This realizes a rational $t$th power on this factor.

Conversely, if a twist $w$ has period $h\mid k$, its component
of $w^h$ lies in $K^\times$ and is everywhere locally an
$h$th power at finite places. It cannot be an $h$th power
in $K$, since raising to $k/h$ would put $a_K$ in $K^{\times k}$.
The same theorem forces $t\mid h$. Maximality allows the
local roots to be chosen independently across the field
factors, proving the formula.
\end{proof}

Wang's example of $16$ as a local eighth power away from $2$
\cite[Example~VIII.2.2]{Milne} gives a nonprincipal module
once the dyadic root is supplied. Put
\[
 t^2=-14,\qquad S=\Z[t],\qquad I=(2,t),\qquad K=\Q(t).
\]
Then $I^2=2S$ since $4$ and $14$ generate $2\Z$,
and $I$ is nonprincipal. It has index two, whereas
$x^2+14y^2=2$ has no integral solution.
In the product of local algebras choose a central $w$
as follows. At $2$ take $s^2=-7$ in $\Z_2^\times$
(which exists since $-7\equiv1\pmod8$) and put
$w_2=t/s$, so $w_2^2=2$. At an odd prime use a square
root of $2$ or of $-2$ when one exists in $\Z_p^\times$.
Otherwise $-1$ is a square and $w_p=1+\sqrt{-1}$
works. These choices give $w^8=16$. The fourth power
equals $4$ at $2$ and $-4$ at $5$, so $w^4\notin K$.
Locally $w_pS_p=I_p$ at every prime,
including $2$ where $2/w_2=w_2$.
Thus $L=w^{-1}I\subset\widehat S$ has completion
$\widehat S$, $L^8=S$, and period eight. Give uniform
mass to $2/w,t/w$, an integral generating basis of $L$.
As an $S$-module $L$ represents the nonprincipal ideal
$I$. Proposition~\ref{prop:one} excludes period one. Since
$S$ is the full ring of integers of $K$, Corollary~\ref{cor:wang}
makes the minimum period divisible by eight. Thus every
realization of this length-eight array has period eight.

Taking $3$-by-$3$ matrices over these lattices gives a
noncommutative example with the same period. As an
$S$-module the twisted lattice has determinant class
$[I]^9=[I]$, while the recovered order has trivial
determinant class.

\section{Singular trace pairings}\label{sec:singular}

For an arbitrary system write
$J_p=\operatorname{rad}(D_p)$ for the Jacobson radical,
$\bar D_p=D_p/J_p$ and $\bar A_p$ for the image of $A_p$
in $\bar D_p$. Use bars for the product of these quotients
and for the projected law. All product traces factor through
this projection, since the radical is a nilpotent ideal.
The induced trace on $\bar D_p$ remembers the multiplicities
of the simple modules in $D_p$.

\begin{theorem}[Classification of tight lengths]\label{thm:singular}
If a length $k\geq3$ is tight, the dimensions of $\bar D_p$
over $\Q_p$ are equal, and $\bar\mu$ is purely atomic.
Either $k$ is the only tight length, or the tight lengths
are $h\Npos$ for some $h\mid k$. In the second case the
projected system with its own regular trace has the same
tight lengths and satisfies Theorem~\ref{thm:period}.

Across all systems the possible sets of tight lengths are
exactly the subsets of $\{1,2\}$, the singletons $\{k\}$
for $k\geq3$, and the sets $h\Npos$ for $h\geq1$.
\end{theorem}
\begin{proof}
Denote the induced trace by $\lambda_p$ and the regular
trace of $\bar D_p$ by $\bar T_p$. There is a central unit
$c_p$ in $\bar D_p$ with
\[
                \lambda_p(x)=\bar T_p(c_px).
\]
Indeed, filter the left regular module by the powers of $J_p$,
starting with $D_p$. Its successive quotients are modules over
$\bar D_p$. After extension to an algebraic closure, a matrix
factor of size $b$ contributes $a$ copies of the column module
across the filtration, including $b$ copies in $D_p/J_p$.
Thus its two traces are $a$ and $b$ times matrix trace,
respectively. The ratios $a/b$ descend by Galois invariance,
or by uniqueness under the nonsingular pairing of $\bar T_p$.
In particular the pairing of $\lambda_p$ is nonsingular and
the coordinates of $c_p$ belong to the fixed finite set
$\{a/b:1\leq b\leq a\leq d\}$ of positive rationals.

Choose $p_0$ where $\dim_{\Q_p}\bar D_p$ is largest, say $r$.
As in the integral frame argument, take $r$ words $h_i$ of
length $k-1$ forming a basis modulo $p_0$ in $\bar A_{p_0}$
with $\lambda(Xh_i)\in\Z$ almost surely for the projected
draw $X$. Choose $r$ points $g_j$ from this common full-measure
set forming another basis modulo $p_0$. The determinant of
$(\lambda(g_jh_i))$ is a nonzero integer. At every prime this
forces dimension at least $r$, hence exactly $r$. Each
$\bar A_p$ is free of that rank over $\Z_p$.

The nonsingular pairings of $\lambda$ give the determinant
argument of Lemma~\ref{lem:frame} on $\bar A$. It yields
atomicity of $\bar\mu$ and full lattices $\bar L$ and
$\bar L^2$. The construction in
Section~\ref{sec:cyclic} gives a semisimple rational algebra
$B$ and a central unit $z$ with $\Q\bar L^j=z^jB$.
Writing $c=(c_p)_p$, the trace duality argument for $\bar T$
gives the exact test
\[
                \tau_j=0 \quad\Longleftrightarrow\quad
                cz^j\in Z(B)^\times .
\]
Here integrality of $\lambda$ on $\bar A$ follows by lifting
to $A$. If $i<j$ are both tight, division gives
$z^{j-i}\in Z(B)^\times$, hence also
$c^{j-i}=(cz^i)^{j-i}/(z^{j-i})^i\in Z(B)^\times$.
On the finite set of positive ratios above, the map
$t\mapsto t^{j-i}$ is injective. Rational interpolation gives
a single polynomial $P$ with $P(t^{j-i})=t$ on that set.
Consequently $c=P(c^{j-i})\in Z(B)^\times$, so the test
reduces to $z^j\in Z(B)^\times$ at every length. This is
exactly the test for the regular trace on the quotient.

To realize a singleton $\{k\}$ for $k\geq3$, let $N=2^k$.
At all primes except $3$ take
\[
       A_p=(\Z_p[t]/(t^N))\times\Z_p ,
\]
and at $3$ interchange the two factors. In constant
coordinates the weights are $(N,1)$ away from $3$ and
$(1,N)$ at $3$. Take the uniform law on the two coordinate
vectors, scaling them at $3$ by $2$ and $1/2$ respectively.
Add independent Haar noise in the product of the nilpotent
ideals $(t)$. The support generates every finite quotient
and the law is nonatomic. A mixed word has trace zero.
At length $j$ the two constant words have traces $N,1$
away from $3$ and $2^j,N2^{-j}$ at $3$. These agree exactly
at $j=k$.

For the four subsets of $\{1,2\}$ use coordinatewise rings.
Haar measure on $\Zhat$ gives the empty set, since a product
of independent Haar draws at a single prime has no atoms,
by conditioning on all but one draw. For the other three
sets take a uniform basis law, changing the basis only at $7$.
\begin{itemize}
\item For $\{1\}$ use $(2,-1),(0,1)$ in rank two. Their
coordinate sums are one and $2^j+(-1)^j>1$ for $j\geq2$.
\item For $\{2\}$ take the columns of
$\frac15\left(\begin{smallmatrix}3&-4\\4&3\end{smallmatrix}\right)$.
The pair form is unchanged by orthogonality. The first
column gives $(3/5)^j+(4/5)^j=1$ only for $j=2$.
\item For $\{1,2\}$ use $\frac23\mathbf{1}\mathbf{1}^{t}-I_3$,
where $\mathbf{1}=(1,1,1)^t$. This orthogonal matrix fixes
$\mathbf{1}$. For $j>2$ the sum of the $j$th powers of a
column is strictly less than the sum of its squares.
\end{itemize}
Each matrix is invertible over $\Z_7$, and the repeated
first column has trace one away from $7$. The scalar twists
of Theorem~\ref{thm:interval} realize all $h\Npos$.
\end{proof}

\section{The arithmetic information in pair traces}

In the $\{2\}$ example the change of basis at $7$ preserves
the marked pair form. How many different local Brauer invariants
can occur among orders with a fixed integral pair form?

\begin{theorem}[Number of local patterns]\label{thm:odd}
Fix $m$ distinct rational primes and a degree $b\geq1$.
Among orders in central simple $\Q$-algebras of degree $b$
with one common integral regular trace pairing, the maximum
number of distinct tuples of local Brauer invariants at these
primes is
\[
                 \left(\frac{b}{\gcd(b,2)}\right)^m .
\]
The maximum is attained on one additive lattice with the
same identity, centre $\Z1$ and generating law.
\end{theorem}
\begin{proof}
Divide the regular form by $b$ over $\Q$ to obtain the
reduced trace form. Every local invariant lies in
$\frac1b\Z/\Z$. When $b$ is even, the Hasse--Witt invariant
of the reduced trace form of an algebra $D$ is
\[
         \binom{b/2}{2}(-1,-1)+\tfrac b2[D]
         \quad\text{in }\operatorname{Br}(\Q)[2]
\]
by the trace form formula \cite[Theorem~1]{LM}, in the
notation of \cite[Theorem~3]{Berhuy}, with $(-1,-1)$ the Hamilton
quaternion class. Thus differences of local invariants are
killed by $b/2$. This gives the upper bound in both parities.

Put $l=b/\gcd(b,2)$. Prescribe arbitrary multiples of $1/l$
modulo one at the marked primes, balance their sum at one
further finite prime and prescribe zero elsewhere. The global
Brauer exact sequence gives the class, and over $\Q$ its index
equals its order \cite[Theorems~VIII.4.2 and VIII.2.6]{Milne}.
Thus its division representative has degree dividing $l$.
Taking matrices gives degree $b$.

For even $b$ the displayed formula gives the same Hasse--Witt
invariant as for the split algebra. The dimensions and
determinants agree by the same reference, and all algebras
split at infinity. Local classification and Hasse--Minkowski
therefore give rational isometry. For odd $b$ the rational
pair form is the split one by the odd-degree
argument recalled in \cite[Introduction]{Reichstein}. Indeed
a maximal subfield of the division representative splits the
algebra and has odd degree. Over it the regular pairing is
$b$ times the matrix trace pairing. Springer's odd-degree
theorem applied to the difference of the two forms and Witt
cancellation give the isometry over $\Q$. It can be chosen
to fix $1$ by Witt extension, since $T(1)=b^2$.

Transport the multiplications to the common trace space of
$M_b(\Q)$ and choose a rational basis $1,e_1,\ldots,e_{b^2-1}$
with the $e_i$ of trace zero. Take a single positive integer
$N$ clearing all structure constants of all these tables.
Then
\[
                   \Z1+\sum_i\Z N e_i
\]
is an order for every table. Indeed the nonconstant
coordinates of $(Ne_i)(Ne_j)$ in the original basis are
divisible by $N$. The intersection with the scalar line
is $\Z1$. Give the displayed basis the same uniform law
for every table.
\end{proof}

Thus rank nine is the first central simple rank allowing
more than one pattern, with three independent choices at
each marked prime. For quaternion classes the following
construction gives explicit isometries using quadratic
identities and congruences.

\begin{theorem}\label{thm:pairs}
Given $m$ distinct primes $p\equiv3\pmod4$, there are
$2^m$ additively generated measured orders of rank
sixteen with the same marked integral regular trace
pairing, identity, centre and law, whose rational
algebras realize every pattern of split and nonsplit
local behavior at those primes. In particular all their
pair-trace statistics, including all additive quotient
entropies of the pair functional at every primary
depth, agree.
\end{theorem}
\begin{proof}
Write $D(a,b)$ for the quaternion algebra with basis
$1,i,j,ij$, $i^2=a$, $j^2=b$, $ji=-ij$, for $a>0$,
$b=\pm1$. On the integral matrix-unit basis of
$M_2(D(a,b))$ the regular trace form is
\[
 8\left(\langle1,1\rangle\oplus
   \begin{pmatrix}0&1\\1&0\end{pmatrix}\right)
       \otimes\langle1,a,b,-ab\rangle.
\]
Indeed the two columns contribute twice the regular
quaternion trace of the diagonal entries, and that
trace is four times the scalar part.

If $a=x^2+y^2+1$, the forms for the two signs of $b$
are integrally isometric fixing the identity. The
$j,ij$ coordinates change sign. On their off-diagonal
matrix positions negate one entry in each hyperbolic
pair. On their diagonal positions the form, up to scale
and permutation, is $\langle1,1,-a,-a\rangle$, the norm
of $D(-1,a)$. Left multiplication there by $x+yi+j$
has norm multiplier $-1$ by quaternion conjugation
and multiplicativity of the norm. It is an integral
automorphism since its norm is a unit. This gives
the required isometry.

For each subset of the prescribed primes choose
$a=x^2+y^2+1$ of valuation one at its members
and valuation zero at the other prescribed primes.
At a member solve $x^2+y^2=-1$ modulo $p$ by
intersecting two subsets of size $(p+1)/2$. A
nonzero coordinate may be adjusted modulo $p^2$
to force valuation exactly one. At a nonmember
take $x=y=0$ modulo $p$. Use the Chinese remainder
theorem to combine these choices.

The algebra $D(a,1)$ splits via $j=\operatorname{diag}(1,-1)$
and $i=\left(\begin{smallmatrix}0&a\\1&0\end{smallmatrix}\right)$.
At a member prime the norm of $D(a,-1)$,
$u^2+v^2-a(w^2+t^2)$, is anisotropic since nonzero
sums of two squares have even valuation when $-1$
is nonsquare in the residue field. At a nonmember
$a$ is a unit and is a sum of two squares
$c^2+d^2$ in $\Z_p$, by the same residue intersection
and simple lifting. The matrices
$j=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$,
$i=\left(\begin{smallmatrix}c&d\\d&-c\end{smallmatrix}\right)$
give a splitting.

Transport the rational pair forms to the trace space of
$M_4(\Q)$ by these identity-preserving isometries. The
common denominator construction in Theorem~\ref{thm:odd}
gives the common lattice and law. The maps from this lattice
to its dual given by the pairings agree, so their reductions
and all additive quotients have identical laws.
\end{proof}

\section{The division index from entropy}

The rank of a primitive slice of the ordered triple trace
is the dimension of a principal right ideal. Its image
modulo $p^n$ is a finite group. The entropy of the uniform
law on this group measures how much of the rank is visible
at depth $n$.

Fix a simple factor of the rational local algebra using a
primitive central idempotent. Write it as $D=M_m(\Delta)$
with centre a finite
extension $F/\Q_p$ of degree $f$, where $\Delta$ is a
central division algebra over $F$ of dimension $s^2$.
Write $b=ms$ and
$d_0=\dim_{\Q_p} D=fb^2$. Let $O$ be any full unital
$\Z_p$-order in $D$, for example the projection of the
completed order. Write $T$ for the regular trace of $D$
over $\Q_p$. The trace pairing gives the map
$G:O\to O^\vee$, $G(x)(y)=T(xy)$.
Let $a$ be its largest Smith valuation. Equivalently
$p^aO^\vee\subset G(O)$ with $a$ minimal.
The value $a$ is determined by the image lengths of pair
trace maps modulo increasing powers of $p$. Indeed the
increment of $\log_p|\im(G\bmod p^n)|$ from depth $n-1$
to $n$ counts the Smith valuations less than $n$. The
first increment equal to $d_0$ occurs at $n=a+1$.

At depth $n$, for each primitive $x\in O$ (nonzero
modulo $p$), let $Y$ be uniform on $O/p^nO$ and let
$Z_x$ be the random functional
\[
        w\longmapsto T(xYw)\pmod {p^n}.
\]
Write $H$ for Shannon entropy in natural logarithms and set
$M_n=\min_x H(Z_x)/\log p$.
The law of $Z_x$ is uniform on the image of the
linear map with matrix $G L_x$, where $L_x$ is left
multiplication by $x$.

\begin{theorem}\label{thm:index}
Put $r=fbs$. For every $n\geq1$,
\[
            r(n-2a)\leq M_n\leq rn .
\]
In particular, for $n>2ab$ the local division index is
\[
              s=\left\lceil\frac{M_n}{fbn}\right\rceil .
\]
For $n>2a(\sqrt b+1)$ it is the least positive
divisor of $b$ greater than or equal to $M_n/(fbn)$.
If $b$ is prime, $n>2ab/(b-1)$ suffices for this divisor rule.
\end{theorem}
\begin{proof}
The least dimension of a nonzero right ideal of $D$
over $\Q_p$ is $r$. Indeed $xD$ consists of all matrices
whose columns belong to the image of $x$ on $\Delta^m$.
A rank-one matrix therefore attains the minimum
$fms^2=r$. Scale such a matrix by a power of $p$
to be primitive in $O$. Then $GL_x$ has rank $r$,
giving the upper bound by reduction of its Smith form.

For any primitive $x$ some $y\in O$ satisfies
$v_p(T(xy))\leq a$. Otherwise
$Gx\in p^{a+1}O^\vee\subset pG(O)$, contrary to
primitivity. At least one eigenvalue of left multiplication
by $xy$ has valuation at most $a$, since their sum is
$T(xy)$. The sum of the generalized eigenspaces for
\emph{all} eigenvalues of valuation at most $a$ is
defined over $\Q_p$ by Galois invariance of the extended
valuation. Explicitly it is the kernel of the product of
the corresponding characteristic factors with multiplicities,
evaluated at $L_{xy}$. Right multiplications commute with
$L_{xy}$, so this nonzero space is a right ideal and has
dimension at least $r$.

Thus $\bigwedge^r L_{xy}$ has an eigenvalue of
valuation at most $ra$. If every $r$-minor of $L_{xy}$
were divisible by $p^{ra+1}$, division of the exterior
matrix by that power would give an integral matrix with
an eigenvalue of negative valuation, impossible by
its monic characteristic equation. The least
valuation of the $r$-minors equals the sum of the
first $r$ Smith valuations. Because $L_{xy}=L_xL_y$
and $L_y$ is integral, this sum for $L_x$ is at
most $ra$, by Cauchy--Binet. Applying the same argument
to $p^aL_x=(p^aG^{-1})GL_x$ bounds the sum for $GL_x$
by $2ra$. If $e_i$ are its Smith valuations (with
$+\infty$ for zero entries), its image entropy reads
\[
 \frac{H(Z_x)}{\log p}=\sum_i(n-e_i)_+
             \geq rn-\sum_{i=1}^r e_i\geq rn-2ra .
\]
Taking the minimum gives
$s(1-2a/n)\leq M_n/(fbn)\leq s$. The interval has length
less than one if $n>2ab$. For the divisor rule only the
previous divisor $t<s$ of $b$ needs to be excluded, and
there is none when $s=1$. It suffices that $n>2as/(s-t)$.
Since $b/t$ and $b/s$ are distinct integers,
\[
 \frac{s}{s-t}=1+\frac{t}{s-t}\leq1+t,\qquad
 \frac{s}{s-t}=\frac{b/t}{b/t-b/s}\leq b/t .
\]
Use the first bound for $t\leq\sqrt b$ and the second
otherwise. For prime $b$ the only comparison is $t=1,s=b$.
\end{proof}

The minimum in Theorem~\ref{thm:index} is also a quotient
entropy measurement. If $Z$ is uniform on a subgroup
$J$ of a finite module and $0<c<n\log p$, then
\[
 \min_U \left(H(Z\bmod U)+c\frac{\log|U|}{n\log p}\right)
              =c\frac{\log|J|}{n\log p}.
\]
The minimum ranges over additive subgroups. Replacing $U$
by $U\cap J$ preserves the entropy and weakly decreases
the second term. For $U\subseteq J$ the difference from
the value at $J$ is $(1-c/(n\log p))\log[J:U]$.
Thus taking $Z=Z_x$, minimizing also over primitive $x$
and multiplying by $n/c$ gives $M_n$.
For a longer ordered tensor observe the
multilinear functional on the remaining slots. Precomposition
by their product map preserves image cardinality because
that map on the tensor product is surjective.

In particular the minimum determines the ramification
condition $s>1$ and the exponent $b(1-1/s)$ of the algebra's
reduced discriminant at the marked centre place.
Theorems~\ref{thm:odd} and~\ref{thm:pairs} give orders with
identical pair forms and different indices. The following
symmetry explains why slice sizes lose the sign of the
invariant. Section~\ref{sec:orientation} recovers its numerator
from the ordered table.

\begin{proposition}[Opposite algebras]
For $O$ and $O^{\rm op}$ on the same additive lattice, every
marked $x$ gives the same Smith valuations of $GL_x$ and
the same image entropies at every depth. If $s>2$, their
local Brauer invariants are distinct.
\end{proposition}
\begin{proof}
Left and right regular traces coincide, as one sees after
splitting the algebra into matrix factors. At fixed $x$
the opposite triple form is
\[
       (y,w)\longmapsto T(wyx)=T(xwy).
\]
Its matrix is the transpose of the original slice, hence
has identical Smith entries. The opposite algebra represents
the negative Brauer class. Its invariant is $-u/s$ if the
original invariant is $u/s$ in lowest terms
\cite[Chapter~IV, \S4]{Milne}. These differ modulo one
exactly when $s>2$.
\end{proof}

\section{Addition and multiplication from an anonymous table}\label{sec:anonymous}

The entropy of a uniform linear image gives its cardinality.
We now retain which entries of a table are equal. We call
a table \emph{anonymous} if the same set of point labels is
used in each slot and the same set of value labels throughout.
The point labels and the value labels can be permuted independently.
The input consists of the point set and the partition of its
ordered tuples into equal-value classes.

Let $\mathcal O$ be a complete discrete valuation ring with
uniformizer $\pi$. Let $A$ be an associative unital
$\mathcal O$-algebra free of rank $n$ as a module
and $t:A\to\mathcal O$ a linear functional satisfying
$t(xy)=t(yx)$. Suppose the pairing $b(x,y)=t(xy)$ has Smith
valuations
\[
           0\leq a_1\leq\cdots\leq a_n=a<\infty .
\]
Write $X=A/\pi^N A$ and let $I_j$ denote the image of
$\pi^j\mathcal O$ in $\mathcal O/\pi^N$.

\begin{theorem}[One anonymous table]\label{thm:anonymous}
Suppose $n\geq2$ and $N>a_2$. For any $k\geq3$ the single table
\[
              (x_1,\ldots,x_k)\longmapsto
              t(x_1\cdots x_k)\bmod\pi^N,\qquad x_i\in X,
\]
determines a quotient of the point set with its addition and
determines the ring $A/K$ up to isomorphism, where
\[
 A_2=\{y\in A:b(y,A)\subseteq\pi^{a_2}\mathcal O\},
 \qquad K=\{x\in A:b(x,A_2)\subseteq\pi^N\mathcal O\}.
\]
As an $\mathcal O$-module this ring is isomorphic to
\[
       \bigoplus_{i=1}^n
       \mathcal O/\pi^{(N-\max(a_i,a_2))_+}\mathcal O .
\]
For $1\leq r\leq N-a$ the table determines $A/\pi^r A$
given the image of $\pi^r A$ in the quotient. Over $\Z_p$
this ideal is intrinsic. For $k=3$ a pair table with the
same point and value labels also identifies the original
multiplication on the point classes.
\end{theorem}

\begin{proof}
\emph{Addition on a set of values.}
Regard the first argument as the row index. Its columns
are words of length $k-1$. Their products run over $X$ by
insertion of identities, so the row of $x$ has the same
values as $b(x,-)$. A constant row marks the zero value,
since there is a column with product zero. Write $V_x$ for
the set of values in row $x$. These sets are nested ideals.

Choose rows $x,y$ with $V_y\subseteq V_x$ whose joint image
is $V_x\times V_y$, maximizing $V_y$ by inclusion. We claim
$V_y=I_{a_2}$. The first two Smith rows attain this ideal.
If both row ideals had valuation less than $a_2$, dividing
each row functional by its content and reducing modulo $\pi$
would give two nonzero forms supported on the first Smith
coordinate. Surjectivity onto the product would force these
forms to be independent.

Find a row agreeing with $x$ on the zero fibre of $y$ and
with $y$ on the zero fibre of $x$. The row of $x+y$ is one
choice. Every such row, viewed as a functional of the column
product, vanishes on the common kernel. It therefore factors
through $V_x\times V_y$ by an additive map that is the
identity on both axes. Reading this row at a column with
values $(u,v)$ gives $u+v$. In particular the table gives
addition on $I_{a_2}$.

\emph{The quotient of the point set.}
For $j=k-1,k-2$ retain a suffix of length $j$ if every
completion on the left has value in $I_{a_2}$. The products
of the retained suffixes are precisely the image of $A_2$
in $X$, since the missing slots can have any product.
Cyclicity and associativity make $A_2$ and $K$ two-sided
ideals, and $\pi^N A\subseteq K$.

Identify points with equal rows on the retained suffixes
of length $k-1$. The row of $x$ represents $x+K$, and
coordinatewise addition gives the group $P=A/K$.
In a Smith basis in the second argument, passing from $A$
to $A_2$ multiplies basis vector $i$ by
$\pi^{(a_2-a_i)_+}$. The restricted pairing therefore has
valuations $\max(a_i,a_2)$. This proves the module formula
and gives $K\subseteq\pi^{N-a}A$ when $N>a$.

\emph{Multiplication from two free slots.}
For $x,y\in P$ write $C(x,y)$ for the string of values
on the retained suffixes of length $k-2$ with prefix $(x,y)$.
It depends exactly on the class of $xy$, since the suffix
products again exhaust the image of $A_2$. In particular
the string is well defined on $P$. Choose a point class $e$
by the two table tests
\[
  C(e,x)=C(x,e)\quad(x\in P),\qquad
  x\longmapsto C(e,x)\ \text{is injective}.
\]
The class of $1$ passes both tests. Every successful $e$
is central. Multiplication by $e$ is an injective endomorphism
of the finite-length $\mathcal O$-module $P$, hence bijective.
Define $x*y$ by the unique solution
\[
                         C(e,x*y)=C(x,y).
\]
In the original ring $x*y=e^{-1}xy$. The map $x\mapsto e^{-1}x$
is a ring isomorphism from $(P,+,*)$ to $A/K$. It preserves
the image of every scalar ideal. Over $\Z_p$ that image is
$p^rP$. With a common pair and triple table, matching
$t(xyz)$ to $t(wz)$ for all retained $z$ gives $w=xy$ in
$P$ directly.
\end{proof}

The construction also works on any index set mapping onto
$X$. Repeated representatives give identical rows, and all
the tests use equality and existence of entries. For finite
$X$, an infinite iid sample of a full-support law almost
surely contains every element. Empirical frequencies of the
row classes then give the projected law on the additive quotient.

\subsection{The alphabet in rank one}
On $\F_5$ the permutation $x\mapsto x^3$ preserves every
product table under simultaneous relabelling of inputs and
outputs. It sends $1+1$ to $3$ and fixes $1$. Thus the
anonymous tables admit a nonadditive symmetry in rank one.

In any rank over a finite residue field, augment the table
by the joint law of two independent readings and their sum,
using the same value
labels and full-support inputs. Every pair of values occurs
and its conditional third value gives the sum. This recovers
addition on the entire image $I_{a_1}$. Keeping all suffixes
in the proof then gives the quotient by the ordinary trace
radical $\{x:b(x,A)\subseteq\pi^N\mathcal O\}$.

\subsection{Reading the precision}\label{sec:precision}
For a residue field of size $q<\infty$, the number of
distinct unrestricted rows at depth $N$ is
$q^{\sum_i(N-a_i)_+}$. Indeed the rows are the image of the
pairing modulo $\pi^N$. Successive differences of the base-$q$
logarithms therefore recover all Smith valuations from the
tables across depths.

Over $\Z_p$ in rank $n\geq2$, a single table at $N>a$
gives all Smith valuations. The orders of the cyclic summands
of $P$ give the list $a_2,a_2,a_3,\ldots,a_n$ by subtracting
their base-$p$ logarithms from $N$. The number of unrestricted
rows is $p^{nN-d}$, giving $d=\sum_i a_i$ and hence $a_1$.
For known $n\geq2$, the existence of two rows with nonconstant
values and full joint image detects $N>a_2$. Once these rows
exist, the test $\dim_{\F_p}P/pP=n$ detects $N>a$.

\subsection{The sign of a tight array}
Return to the factorial tower. At level $n$ sample an infinite
iid sequence and partition its ordered $k$-tuples of indices
according to equality of their traces modulo $n!$. Call this
random partition the equality pattern at level $n$. We compare
its law separately at each level.

\begin{theorem}[Equality patterns at all levels]\label{thm:sign}
Let two systems of rank $d\geq2$ satisfy
Theorem~\ref{thm:period} at a common tight length $k\geq3$.
Suppose both laws have full support at every finite level.
Their equality patterns have the same law at every level
if and only if there are an order isomorphism
$\theta:S\longrightarrow S'$ and a central unit
$\xi\in Z(A')^\times$ such that
\[
        \mu'=(\xi\widehat\theta)_*\mu,\qquad
        \xi^k\in\{1,-1\}.
\]
In particular the joint integer arrays agree in law after
one common choice of sign.
\end{theorem}
\begin{proof}
Choose a positive integer $D$ divisible by the absolute
determinants of the two regular trace pairings on $S,S'$.
At every prime the largest Smith valuation of either pairing
is at most $v_p(D)$.

At modulus $M=n!$ the row argument of
Theorem~\ref{thm:anonymous} works over $\Z/M\Z$ by taking
the product of the local constructions. Indeed the row
ideals are products of local ideals. Among pairs with
$V_y\subseteq V_x$ and full joint image, the greatest
possible $V_y$ is the product of the local second Smith
ideals. Each component is bounded by the local row argument,
and simultaneous attainment follows by the Chinese remainder
theorem. Where the second Smith ideal is zero, every pair of
nonconstant rows depends on a single Smith coordinate and
cannot have full joint image. A zero row attains the zero
ideal there. The two-axis rule recovers
addition on this product ideal $I$. In particular
$D(\Z/M\Z)\subseteq I$. The same suffix tests then give
the additive quotient $P$ and the strings $C(x,y)$.

Fix $r\geq2$ and choose $M$ divisible by $rD$.
The restricted Smith valuations show that the quotient
kernel in $A$ lies in $rA$, and likewise in $A'$. Couple
the two sequences at this level over their common equality
pattern. Almost surely each sequence visits every point
with its prescribed frequency. The common partition identifies
the observed value labels. The row construction gives an
additive bijection $f:P\to P'$ matching all sampled classes
and their masses. Indeed the partition selects the same
retained suffixes in both sequences, and the two-axis rule
identifies addition on $I$ and $I'$. These cyclic subgroups
of $\Z/M\Z$ have equal size, hence coincide. The induced
automorphism is multiplication
by a unit modulo $|I|$, which lifts by the Chinese remainder
theorem to a unit $\lambda_M$ modulo $M$.

The class of $1$ in $P$ passes the two tests for $e$.
Its image $\eta=f(1)$ is therefore a central unit in $P'$.
Transporting $C(1,xy)=C(x,y)$ gives
$\eta f(xy)=f(x)f(y)$. Thus $\eta^{-1}f$ is a ring
isomorphism. Reducing the two quotient rings modulo $r$
gives an isomorphism $\theta_r:A/rA\to A'/rA'$ and a
central unit $\xi_r$ such that $\xi_r\theta_r$ transports
the laws. For every $x\in A$ choose sample indices with
residues $(Dx,1,\ldots,1)$ modulo $M$. The corresponding
trace $D\,T(x)$ belongs to $I$ modulo $M$, so the matched
trace is $\lambda_M D\,T(x)$ modulo $M$. On the other hand,
the matched inputs reduce modulo $r$ to the images under
$\xi_r\theta_r$. Comparing the two evaluations gives
\[
       D\,T'(\xi_r^k\theta_r(x))\equiv
       D\,\lambda_M T(x)\pmod r .
\]

Take $r$ through the factorials. The triples consisting of
the isomorphism, the central unit and the scalar unit modulo
$r$ satisfying these conditions form a finitely branching
tree under reduction. There are nodes at every height.
An infinite path gives a ring isomorphism $\Theta:A\to A'$,
a central unit $\xi$ transporting the law via $\xi\Theta$,
and $\lambda\in\Zhat^\times$. Cancelling $D$ in $\Zhat$ gives
\[
                  T'(\xi^k\Theta(x))=\lambda T(x).
\]
Trace duality at every prime implies $\xi^k=\lambda 1$.
Some length-$k$ word of atoms has nonzero integer trace, since
$L^k=S$ and $T(1)=d$. Its transported trace is also an
integer, so $\lambda\in\Q^\times\cap\Zhat^\times=\{1,-1\}$.
Finally $L'=\xi\Theta(L)$ implies $S'=\xi^k\Theta(S)=\Theta(S)$.
Restricting $\Theta$ gives $\theta$. Conversely a common
sign preserves every equality pattern.
\end{proof}

For odd $k$ the sign ambiguity occurs already on $\Z^2$.
Give every lattice point positive mass and take the mass
of $(1,0)$ greater than $2^{-1/k}$. Negating the samples
reverses all $k$-fold traces. The constant word in $(1,0)$
has probability greater than $1/2$ and trace one, so the
two trace laws are distinct.

\subsection{Periods after forgetting the sign}
Under the hypotheses of Theorem~\ref{thm:sign}, write
$\mathcal H(F)$ for the set of periods returned by
Theorem~\ref{thm:recognition}, taking the empty set on
rejection. Negating the array preserves its first-slot
kernel and hence its lattice and atom law.

\begin{corollary}\label{cor:unsigned}
Write $k=2^\nu l$ with $l$ odd. The periods compatible
with the equality patterns form the single divisibility
interval $\mathcal H(F)\cup\mathcal H(-F)$. If both sets
are nonempty, their minima have the same odd part. Thus
the larger minimum divides $2^\nu$ times the smaller.
For odd $k$ the two sets coincide. For every even $k\geq4$
one can have
\[
       \mathcal H(F)=\{h:h\mid k\},\qquad
       \mathcal H(-F)=\{h:2^\nu\mid h\mid k\}.
\]
\end{corollary}
\begin{proof}
Theorem~\ref{thm:sign} gives the inclusion in the union.
Conversely, in the recognition theorem use the atom law
on the common lattice. Its reduction has full support modulo
every $n!$, since each realization identifies the completion
of the lattice with that of its order. Either sign gives
the same equality patterns. The proof of
Theorem~\ref{thm:interval} applies with $U$ replaced by
the image in $C$ of the group of central units satisfying
$\xi^k\in\{1,-1\}$. This image lies in $C[k]$ because both
signs are rational, and it contains all the scalar twists
used to realize multiples of the minimum.

If both signs occur, the tests of Theorem~\ref{thm:recognition}
use the same $S,g,J$ for $F$ and $-F$, with opposite
coefficients $a$ and $-a$. The ratio $\xi$ of the two local
solutions preserves $\widehat S$ and satisfies $\xi^k=-1$.
Twisting by $\xi^l$ also changes the sign.
Its class in $C$ has order dividing $2^\nu$, since
$(\xi^l)^{2^\nu}=-1$. Multiplication by this class bijects
the two cosets of $U$ and preserves the odd part of each
order. The least orders therefore have the same odd part.
For odd $k$ the map $x\mapsto-x$ identifies $F$ with $-F$.

For even $k$ put $r=2^\nu$, let $\zeta$ have order $2r$,
and take an odd prime $p$ admitting a primitive
$2r$th root $\eta\in\Z_p^\times$, as in the proof of
Theorem~\ref{thm:interval}. Put
\[
          B=\Q(\zeta),\qquad S=\Z+p\Z[\zeta].
\]
The two square roots of $-1$ in $B$ are $\pm\zeta^{r/2}$.
Neither lies in $S$, since $1,\zeta,\ldots,\zeta^{r-1}$
form a basis of $\Z[\zeta]$. Take $F$ to be the ordinary
length-$k$ trace tensor on $S$, with a law giving every
point positive mass. Period one occurs, hence all divisors
of $k$ occur. In $\widehat S$ take $\xi_p=\eta$ and
$\xi_\ell=\zeta$ at every other prime, where
$S_\ell=\Z_\ell[\zeta]$. Then $\xi^r=-1$ and, since $l$
is odd, $\xi^k=-1$. Thus $\xi S$ realizes $-F$ with period
dividing $r$.

By Theorem~\ref{thm:array}, after identifying the recovered
orders every realization of $-F$ has lattice $wS$ with
$w\in\widehat S^\times$ and $w^k=-1$. If $r\nmid h$ for
its period $h$, then $h\mid k/2$
and $w^h\in B\cap\widehat S=S$. Hence $w^{k/2}$ would be a
square root of $-1$ in $S$. Thus $r\mid h$, giving precisely
the stated interval by Theorem~\ref{thm:interval}.
\end{proof}

\subsection{Generating support and full support}
Even joint equality patterns at every level and any fixed
finite collection of lengths can fail to determine the trace
laws for additively generating supports. Let $K$ be the
largest observed length and choose a prime $p>2^K$.
On the coordinatewise ring $\Z^2$ take the uniform laws
on the two triples
\[
        (1,0),\ (0,1),\ (2,0)
        \qquad\text{and}\qquad
        (1,0),\ (0,1),\ (2+p!,0).
\]
Both contain an additive basis. Couple the draws by their
positions in the triples. For $n<p$ the corresponding draws
agree modulo $n!$. For $n\geq p$ every observed trace is
zero or $a^j$ with $0\leq j\leq K$, where $a=2$ or $2+p!$.
In both systems these $K+2$ values are distinct modulo $p$,
so equality modulo $n!$ has the same pattern in the two
samples. At length $K$ the largest integer traces are $2^K$
and $(2+p!)^K$. Thus the joint laws differ even up to sign.

\section{The local Brauer invariant from ordered traces}\label{sec:orientation}

The opposite algebra transposes every triple slice. The
direction of multiplication appears in the two actions of
a finite field on the first radical quotient. We determine
the depth at which the trace table recovers those actions.

Let $F$ be a nonarchimedean local field with valuation ring
$\mathcal O_F$, uniformizer $\pi$ and residue field $\F_q$.
Write $D=M_m(\Delta)$ with $\Delta$ a central division algebra
of degree $s$ over $F$, and put $b=ms$. Let $L$ be a maximal
$\mathcal O_F$-order in $D$ with Jacobson radical $\mathfrak P$.
We use reduced trace $t=\Tr_{\rm red}$ over $F$ and the
arithmetic Frobenius convention for the Brauer invariant.

\begin{theorem}[Depth of the reduced trace]\label{thm:orientation}
Fix $k\geq3$. For $b>1$ the anonymous table of
$t(x_1\cdots x_k)$ on $L/\pi^N L$ modulo $\pi^N$ determines
the ring
\[
                        L/\mathfrak P^{s(N-1)+1}.
\]
At depth one it determines $m$ and $s$.
At depth two it determines $L/\pi L$ and
$\operatorname{inv}_F D$. For fixed $m$ and $s>2$, all
numerators of denominator $s$ give identical ordered trace
tables modulo $\pi$ at every length under a common additive
identification fixing $1$.
\end{theorem}
\begin{proof}
The local classification
\cite[Chapter~XII]{Serre}, \cite[Chapter~IV, \S4]{Milne}
gives an unramified extension $E/F$ of degree $s$ with
arithmetic Frobenius $\sigma$ and a presentation
\[
 \Delta=\bigoplus_{i=0}^{s-1} E\Pi^i,\qquad
 \Pi^s=\pi,\qquad \Pi a=\sigma^u(a)\Pi .
\]
For $s>1$ take $1\leq u<s$ prime to $s$. If $uv\equiv1\pmod s$,
then $\Pi^v$ induces $\sigma$ by conjugation and has valuation
$v/s$ for the valuation extending $v_F(\pi)=1$. Thus
$\operatorname{inv}_F D=v/s\bmod\Z$. For $s=1$ take $\Pi=\pi$.
In these coordinates the valuation of $\sum_i c_i\Pi^i$
is the minimum of $v_E(c_i)+i/s$, since the finite values
have distinct fractional parts. Hence
$\mathcal O_\Delta=\bigoplus_i\mathcal O_E\Pi^i$.
After conjugation we have $L=M_m(\mathcal O_\Delta)$,
$\mathfrak P=M_m(\Pi\mathcal O_\Delta)$ and
$\mathfrak P^s=\pi L$.

On $\Delta$ the reduced trace is the field trace of the
degree-zero coefficient, as one sees from the diagonal of
the left action on the right $E$-space with basis $\Pi^i$.
On matrices take the sum over diagonal entries.
The degree-zero block of $t(xy)$ is perfect by unramified
trace duality. Block $i>0$ pairs with block $s-i$ by
\[
        (c,d)\longmapsto
           \pi\Tr_{E/F}\bigl(c\,\sigma^{ui}(d)\bigr).
\]
Matrix units pair by transpose. The Smith valuations are
therefore $0$ with multiplicity $m^2s$ and $1$ with
multiplicity $m^2s(s-1)$. Since $m^2s\geq2$, the first two
valuations coincide. Theorem~\ref{thm:anonymous} recovers
the quotient by the full trace radical at depth $N$.
The block calculation identifies that radical in $L$ as
\[
       \{x:t(xL)\subseteq\pi^N\mathcal O_F\}
       =\pi^{N-1}\mathfrak P
       =\mathfrak P^{s(N-1)+1}.
\]
At depth one the quotient is $S=M_m(\F_{q^s})$. Its centre
gives $q^s$ and its dimension over the centre gives $m$.
The point count is $q^{m^2s^2}=|S|^s$, so the two cardinalities
give $s$ and then $q$.

At depth two let $J$ be the radical of the recovered ring
$L/\mathfrak P^{s+1}$. Its nilpotency index is $s+1$,
and quotienting the ring by $J^s$ gives $L/\pi L$.
For $s>1$ the first layer $W=J/J^2$ is the $S$-bimodule
$\mathfrak P/\mathfrak P^2$. Multiplying its matrix entries
by elements of the residue field gives
\begin{equation}\label{eq:radical-frob}
                  wz=z^{q^u}w\qquad(z\in Z(S),\ w\in W).
\end{equation}
The left action of the field $Z(S)$ is faithful, so this
identity determines $u$ uniquely. In the split case $s=1$,
the depth-one quotient already gives $L/\pi L$ and the
invariant is zero.

Finally identify the additive modules for different $u$ by
their $\mathcal O_E\Pi^i$ coefficients and matrix units.
A monomial of positive total $\Pi$-degree either has zero
reduced trace or contains a factor $\pi$. Modulo $\pi$
every word trace is therefore the field trace of the matrix
trace of the product of the degree-zero coefficients. This
formula is independent of $u$.
\end{proof}

For $b=1$ the residue ring is $\F_q$ and the invariant is
zero. For $s=2$ the denominator already fixes the invariant
$1/2$. Thus the second digit distinguishes precisely the
numerators that can vary at fixed index.

The first radical layer also gives an entropy experiment.
For $s>1$ take a generator $z$ of $Z(S)$ over $\F_q$ and
let $Y$ be uniform on $W$. By \eqref{eq:radical-frob},
\[
 H(Yz-z^{q^j}Y)=
 \begin{cases}
 0,&j=u,\\
 \log|W|,&j\ne u
 \end{cases}
 \qquad (0\le j<s).
\]
For $j\ne u$ the difference is multiplication by a nonzero
field scalar. The unique zero gives $u$, whose inverse
modulo $s$ is the numerator.

\subsection{Regular traces and the different}
Suppose $F/\Q_p$ is finite, with ramification index $e$ and
different $\pi^\delta\mathcal O_F$. The regular trace over
$F$ is $b\,t$. Thus its depth $N$ corresponds to reduced
depth $N-v_\pi(b)$ when this is positive. For the scalar
regular trace
\[
                  T(x)=\Tr_{F/\Q_p}(b\,t(x))
\]
the corresponding depth at modulus $p^N$ is
\[
                  h=eN-\delta-v_\pi(b).
\]
Indeed the trace dual of $\mathcal O_F$ is
$\pi^{-\delta}\mathcal O_F$. With a marked centre, evaluating
on scalar multiples by an integral basis determines $b\,t(x)$
modulo $\pi^{eN-\delta}$ by this duality.

There is also a direct calculation for an anonymous scalar
table. Since $t(xL)$ is an $\mathcal O_F$-ideal, for $h\geq1$
we have
\[
 \{x\in L:T(xL)\subseteq p^N\Z_p\}
 =\{x\in L:t(xL)\subseteq\pi^h\mathcal O_F\}
 =\mathfrak P^{s(h-1)+1}.
\]
For $b>1$ the first two Smith valuations over $\Z_p$ coincide.
Indeed let $N_0$ be the first $N$ with $h\geq1$. The pairing
vanishes modulo $p^{N_0-1}$, so every Smith valuation is
at least $N_0-1$. At $N_0$ the quotient above maps onto
$M_m(\F_{q^s})$, whose dimension over $\F_p$ is at least two.
Thus at least two valuations equal $N_0-1$.
Theorem~\ref{thm:anonymous} recovers the
displayed quotient from a scalar table at every $h\ge1$.
For $h\ge2$ its first radical layer gives the invariant.
For $h\le1$ the common identification in
Theorem~\ref{thm:orientation} preserves every scalar word
trace modulo $p^N$, since the reduced trace differences
lie in $\pi\mathcal O_F$. Consequently for $s>2$ the sharp
scalar depth at fixed $F,m,s$ is
\[
                      \left\lceil
                \frac{\delta+v_\pi(b)+2}{e}\right\rceil .
\]

\subsection{Arbitrary orders over \texorpdfstring{$\Z_p$}{Zp}}
We next pass from a full $\Z_p$-order to a maximal order
inside the precision available from the table.

\begin{corollary}\label{cor:nonmax-orientation}
Let $A$ be a full unital $\Z_p$-order in a central simple
algebra $D$ over a finite extension $F/\Q_p$. For its scalar
regular trace pairing let $a$ be the largest Smith valuation,
$d$ the determinant valuation and
$c=\min\{a,\lfloor d/2\rfloor\}$. For any $k\geq3$, one
anonymous ordered $k$-trace table modulo $p^N$ with
\[
                         N\geq a+2c+1
\]
determines the signed local Brauer invariant. The table
determines whether the depth bound holds.
\end{corollary}
\begin{proof}
The rank $n$ is given by the point count $p^{nN}$.
Rank one gives $\Q_p$ and invariant zero. In higher rank
the tests in Section~\ref{sec:precision} detect $N>a$ and
then give $a,d$. Under the depth bound
Theorem~\ref{thm:anonymous} gives the ring $A/p^{2c+1}A$.

Let $L$ be a maximal order containing $A$. Its scalar regular
trace pairing is integral, so
\[
             L\subseteq A^\#=\{x\in D:T(xA)\subseteq\Z_p\}
                       \subseteq p^{-a}A.
\]
Also $2\log_p[L:A]\leq d$ by the determinant change under
inclusion. Together these bounds give $L\subseteq p^{-c}A$.

Enumerate the intermediate lattices $L'$ by their submodules
$U=p^cL'$ between $p^cA$ and $A$. Closure under multiplication
is equivalent to $UU\subseteq p^cU$, a test in the recovered
ring since $p^{2c}A\subseteq p^cU$. Each candidate contains
$1$. Every overorder lies in a maximal order in the same
interval, so a maximal closed candidate is a maximal order.
For this choice of $L$, represent $L/pL$ by $U/pU$.
The product of $u,v\in U$ is represented by the solution
$w\in U$ of
\[
                   p^cw\equiv uv\pmod {p^{c+1}U}.
\]
It is unique modulo $pU$, and $p^{2c+1}A\subseteq p^{c+1}U$
makes the congruence visible at the recovered precision.

Finally $L/pL=L/\mathfrak P^{es}$. Write $J$ for its
radical, $S$ for its semisimple quotient and $W=J/J^2$.
If $J=0$, then $es=1$. Otherwise $W=\mathfrak P/\mathfrak P^2$.
The relation $wz=\varphi(z)w$ for every $w\in W$ determines
an automorphism $\varphi$ of $Z(S)$ by the cyclic presentation.
In the split case it is the identity. In the nonsplit case
\eqref{eq:radical-frob} shows that $\varphi$ has order $s$
and fixed field $\F_q$. Thus its order and fixed field recover
$s$ and $q$ directly. For $s>1$ comparing $\varphi$ with the
powers of $q$-Frobenius gives $u$ and the invariant.
\end{proof}

The centre can also be recovered at this step. In $L/pL$
commutation with the matrix units gives a scalar matrix over
$\mathcal O_\Delta/\pi^e\mathcal O_\Delta$. Commutation with
$\mathcal O_E$ kills each positive $\Pi$-coefficient, since
$\sigma^{ui}(a)-a$ is a unit for a suitable $a$ when
$0<i<s$. Commutation with $\Pi$ fixes the constant coefficient
under $\sigma^u$. The fixed ring of $\mathcal O_E/\pi^e$
is $\mathcal O_F/\pi^e$, as follows by successively lifting
the fixed residue digits. Hence $Z(L/pL)=\mathcal O_F/p\mathcal O_F$.
Quotienting by the ideal generated by its radical gives
$L/\pi L$.

\section{From local trace laws to a global order type}\label{sec:types}

Let $F$ be a number field and $D$ a central simple algebra
of degree $b$ over $F$. At each finite place, an anonymous
ordered reduced trace table of length $k\geq3$ on a maximal
order modulo $\pi_v^2$ determines the local invariant by
Theorem~\ref{thm:orientation}. At a real place the signature
difference of the reduced trace pairing is $b$ in the split
case and $-b$ in the quaternionic case. Indeed the positive
and negative spaces in the split case are the symmetric
and skew-symmetric matrices. In $M_r(\mathbb H)$ they are
the Hermitian and skew-Hermitian matrices of dimensions
$2r^2-r$ and $2r^2+r$, respectively, with $2r=b$.
The corresponding invariants are $0$ and $1/2$. Complex
places split. These data determine $D$ up to $F$-isomorphism
by the global Brauer exact sequence \cite[Theorem~VIII.4.2]{Milne}
and the degree.

Every two maximal orders in $D$ are locally conjugate.
Their separate local trace tables therefore agree at every
depth and length. To distinguish global types, fix a reference
maximal order $L_0$ and take a second maximal order $L$ in the
same $F$-algebra. The product lattice $LL_0$ records their
relative positions.

\subsection{The type group}
Write $D_v=M_{m_v}(\Delta_v)$ at each finite place $v$,
with $\Delta_v$ a division algebra. Let $\mathfrak p_v$ and
$k_v$ be the prime ideal and residue field. Write
$\mathrm{Cl}_D(F)$ for the fractional ideal group modulo
principal ideals generated by elements positive at every
ramified real place, and set
\[
          G_D=\mathrm{Cl}_D(F)/
          \langle m_v[\mathfrak p_v]:v\text{ finite}\rangle.
\]
We take types up to conjugation by $D^\times$, equivalently
up to $\mathcal O_F$-algebra isomorphism by Skolem--Noether.
Write $\widehat D$ for the finite adelic algebra and
$\mathcal N(\widehat L_0)$ for the normalizer of the completed
order. Choosing $g_v$ with $L_v=g_v L_{0,v}g_v^{-1}$ and
$g_v=1$ almost everywhere identifies the type set with
\[
       D^\times\backslash\widehat D^\times/
                           \mathcal N(\widehat L_0).
\]
Indeed the right action leaves each local order unchanged,
the left action gives global conjugation, and intersection
with $D$ recovers the global lattice.

Reduced norm maps this set onto $G_D$. It is a bijection
under the Eichler condition, which holds for $b\ge3$ and
for $b=2$ with a split infinite place
\cite[Theorem~3.1 and Remark~3.2]{LinowitzShemanske}.
For $b=1$ the type set is a singleton. In the ideal description
the coordinate of $L$ is the class of
$\prod_v\mathfrak p_v^{v(\operatorname{Nrd}g_v)}$.
Indeed local normalizer norms have arbitrary unit part and
valuation in $m_v\Z$. The norm from the unramified maximal
subfield of $\Delta_v$ is surjective on units. Placing such
a unit in one diagonal position and $1$ in the others gives
every unit norm. A diagonal matrix with the same division
uniformizer in every position normalizes the order and
contributes valuation $m_v$. The
two-sided ideal calculation below gives the reverse inclusion
by taking $L_v=L_{0,v}$.

\begin{theorem}[Relative product determinant]\label{thm:reduced-type}
Let $M=LL_0$ be the additive span of the ordered products,
and put $H_v=\log|M_v/L_{0,v}|$. Then
\[
 d_v(L,L_0)=\frac{H_v}{b\log|k_v|}\in\Z_{\geq0},
 \qquad
 \mathfrak a(L,L_0)=\prod_{v\ {\rm finite}}
                         \mathfrak p_v^{-d_v(L,L_0)} .
\]
The class of $\mathfrak a(L,L_0)$ in $G_D$ is the reduced
norm image of the type of $L$ relative to $L_0$. Under the
Eichler condition it determines the type. Each $H_v$ is the
entropy of one linear map on a finite tensor product.
\end{theorem}
\begin{proof}
Fix $v$ and write $g=g_v$. The lattice $g^{-1}M_v$ is a
two-sided fractional ideal of $L_{0,v}$. Choose coordinates
with $L_{0,v}=M_{m_v}(\mathcal O_{\Delta_v})$. Multiplication
by matrix units shows that all entries of the ideal range
independently over the same two-sided fractional ideal of
$\mathcal O_{\Delta_v}$. A member of least valuation generates
that ideal, so for a division uniformizer $\Pi$ and some
$j\in\Z$ we have
\[
              M_v=g(\Pi^j I_{m_v})L_{0,v}.
\]
Left multiplication by $h$ on $D_v$ has determinant
$\operatorname{Nrd}(h)^b$, by splitting and acting on the
$b$ columns. Since $M_v$ contains $L_{0,v}$, the valuation
of its relative determinant is the negative of the quotient
length. Therefore
\[
   -\frac{H_v}{\log|k_v|}
       = b\bigl(v(\operatorname{Nrd}g)+jm_v\bigr).
\]
This gives integrality and the asserted class. For a normalizer
element $g$ the left side is zero, giving the valuation
constraint used above.

For the entropy formula take $r$ with $\pi_v^r M_v\subseteq
L_{0,v}$ and use the linear map
\[
 \frac{L_v\otimes_{\mathcal O_v} L_{0,v}}
      {\pi_v^r(L_v\otimes_{\mathcal O_v} L_{0,v})}
       \longrightarrow D_v/L_{0,v},\qquad
       \sum_i x_i\otimes y_i\longmapsto
                    \sum_i x_i y_i+L_{0,v}.
\]
The uniform law on the whole source pushes forward to the
uniform law on $M_v/L_{0,v}$, of entropy $H_v$.
\end{proof}

The relative determinant ideal is $\mathfrak a(L,L_0)^b$.
Its image in $G_D$ is trivial since $m_v\mid b$ at every
finite place. Dividing the valuations by $b$ before taking
the class retains the type. Reversing the product replaces
the relative conjugating element $g_v$ by $g_v^{-1}$.
Thus $\mathfrak a(L_0,L)$ and $\mathfrak a(L,L_0)$ have
inverse classes in $G_D$.

\subsection{Two orders exchanged by transpose}
For $D=M_b(F)$ the type group is $\mathrm{Cl}(F)/b\mathrm{Cl}(F)$.
Relative to $M_b(\mathcal O_F)$, the order
$\End_{\mathcal O_F}(P)$ of a projective lattice $P\subset F^b$
has type $[\det P]$ modulo $b$, by taking local basis
matrices as the $g_v$. Its underlying endomorphism lattice
has trivial determinant class since it is $P\otimes P^\vee$.
Every type occurs for $P=\mathcal O_F^{b-1}\oplus I$.

Take $F=\Q(\sqrt{-23})$, $\omega=(1+\sqrt{-23})/2$,
$\mathcal O_F=\Z[\omega]$ and $I=(2,\omega)$.
The ideal $I$ has norm two and is nonprincipal, since
\[
              N(x+y\omega)=(x+y/2)^2+23y^2/4
\]
never equals two for integral $x,y$. The element $\omega-2$
has norm eight and is a unit at the conjugate prime over
two, so $(\omega-2)=I^3$. The Minkowski bound
$2\sqrt{23}/\pi<3.1$ gives representatives of norm at most
three. The primes over three represent the classes of $I$
and $I^{-1}$ since $(\omega)=I(3,\omega)$. Thus the class
group is cyclic of order three.

Put $L_0=M_3(\mathcal O_F)$ and
$L_\pm=\End_{\mathcal O_F}(\mathcal O_F^2\oplus I^{\pm1})$.
Their types $[I]$ and $[I]^{-1}$ are distinct. Transposition
exchanges $L_+$ and $L_-$ and preserves $L_0$. It preserves
the entire reduced trace pairing, including pairings with
the reference lattice, since
$\Tr(x^t y^t)=\Tr(yx)=\Tr(xy)$.

At the place of $I$, the row exponents of $L_+L_0$ are
$(-1,-1,0)$ and those of $L_-L_0$ are $(0,0,-1)$.
Indeed for local basis exponents $a_i$, the $(i,j)$ entry
of the endomorphism order has exponent $a_i-a_j$, and
right multiplication by the matrix order gives row exponent
$a_i-\max_j a_j$. All other places contribute zero.
The two entropies are therefore $6\log 2$ and $3\log 2$.
The corresponding ideals $I^{-2}$ and $I^{-1}$ recover
the two distinct types.

\end{document}